\documentclass[11pt]{article}
\usepackage[OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.05in]{geometry}
\usepackage{booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\qc}{q_{\mathrm{ch}}}
\newcommand{\R}{\mathcal R}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\title{Equality and global stability in the Kuperberg--V\'igh quadrilateral inequalities}
\author{Jiaren Lyu}
\date{Preprint, version 1}
\begin{document}
\maketitle
\begin{abstract}
Let \(r=3/\sqrt5\). For a planar convex body \(K\), let \(q(K)\) be the least area of an enclosing quadrilateral; for a convex polygon \(P\), let \(\qc(P)\) be the corresponding minimum with each side parallel to a vertex chord of \(P\). Heddon established \(q(K)\le r|K|\) and \(\qc(P)\le r|P|\) by a computer-assisted proof, leaving the characterization of equality open. We give a computer-assisted argument that equality in either inequality holds precisely for affine-regular pentagons. The proof strengthens the threshold hypotheses of Heddon's geometric reductions, derives a weighted inequality for pentagon ear areas, and uses exact rational certificates, including a new parameter check of the chord wall. We obtain a uniform deficit away from zero maximal-pentagon area surplus. Together with Schubr's local stability theorem, this yields global two-sided linear stability in affine-invariant distance from the affine-regular pentagons, for all convex bodies in the classical formulation and for all finite convex polygons in the chord formulation.
\end{abstract}
\par\medskip

\noindent\textbf{Status.} This is a computer-assisted proof proposal, not a peer-reviewed result. The complete new theorems are not formally verified. The final section distinguishes the mathematical dependencies from the computations checked.

\section{Introduction}
Kuperberg \cite{Kuperberg} asked for the sharp constant in the planar enclosing-quadrilateral inequality. The sharp constant and the equality clause are formulated in V\'igh's Conjecture~1.1 \cite{Vigh}; his Conjecture~2.2 further requires the enclosing sides to be parallel to vertex chords. Hong, Ismailescu, Kwak and Park \cite{Hong} proved the sharp result, including equality, for pentagons. Fodor and Grundbacher \cite{Fodor} improved the previously known general constant. Heddon \cite{Heddon} proved both sharp inequalities through exact certificates and Lean formalization on December 21, 2026, explicitly leaving the equality cases open. Schubr \cite{Schubr} obtained linear stability near affine-regular pentagons and a global upper bound on the deficit. We use Heddon's geometric reduction and certificate data as prior results, and Schubr's local theorem. Our contribution is to justify stronger uses of these results that establish global rigidity and the global lower stability estimates; we do not claim the original inequalities, existing certificate witnesses, or their Lean proof as ours.

A convex body is compact, convex, and has nonempty interior. A quadrilateral is understood as a convex hull of at most four points. For polygons the chord directions considered are differences of distinct extreme vertices. If additional collinear vertices are counted, adding admissible directions only decreases the chord minimum, and cannot alter equality on an affine-regular pentagon since the unrestricted minimum already equals the sharp bound there. The minima exist: a disk in the body bounds the distances of the vertices of a bounded-area enclosing quadrilateral from the disk centre, and the unrestricted minimum follows by taking limits. In the chord case there are finitely many candidate direction sets and their support-line offsets are determined by the polygon. All area ratios considered here are invariant under invertible affine maps.

\begin{theorem}[Rigidity]\label{thm:rig}
For \(r=3/\sqrt5\), the equality \(q(K)=r|K|\) holds precisely for affine-regular pentagons. The equality \(\qc(P)=r|P|\) likewise holds precisely for affine-regular pentagons among finite convex polygons.
\end{theorem}
Let \(F(K)\) be the maximum area of the hull of five points of \(K\), with repetitions allowed, and \(S(K)=|K|/F(K)-1\). The maximum exists by compactness. In a polygon with at least five extreme vertices it may be realized by five extreme vertices: with all other points fixed, the hull area as a function of one point is convex, so a maximizing tuple can be chosen at extreme vertices. Add unused extreme vertices if necessary without decreasing area.
\begin{theorem}[Uniform surplus deficit]\label{thm:sur}
For every \(\eps>0\) there is \(\eta(\eps)>0\) such that
\[
 S(K)\ge\eps\implies q(K)/|K|\le r-\eta(\eps)
\]
for every convex body, and
\[
 S(P)\ge\eps\implies \qc(P)/|P|\le r-\eta(\eps)
\]
for every finite convex polygon.
\end{theorem}
Let \(\R\) be the affine-regular pentagons and define Schubr's affine-invariant distance
\[
 \tau(K)=\inf\{\lambda-1:L\in\R,\ o\in L,\ \lambda\ge1,\
 L\subset K\subset o+\lambda(L-o)\}.
\]
\begin{theorem}[Global linear stability]\label{thm:stab}
There is an absolute \(a>0\) such that every planar convex body \(K\) and finite convex polygon \(P\) satisfy
\[
\begin{split}
 a\tau(K)&\le r-q(K)/|K|\le2r\tau(K),\\
 a\tau(P)&\le r-\qc(P)/|P|\le2r\tau(P).
\end{split}
\]
The upper bounds were proved in \cite[Lemma~3.2]{Schubr}. The new assertion is the global lower bound, with no dependence on the number of polygon vertices.
\end{theorem}

\section{Certificate geometry and lower thresholds}
Let \(H=|P|\), let \(M\) be its largest vertex-quadrilateral area, and normalize by the area of a maximum vertex pentagon \(T\) so \(F=1\), \(H=1+S\). We use the five cyclic ear areas \(e_i\), and set \(D_i=1-e_i-e_{i+2}>0\). The pentagon relation and tip-enclosure area formula are
\begin{equation}\label{eq:gauss}
 \sum_i e_i-\sum_i e_i e_{i+1}=1,\qquad
 p_i=e_i(e_{i-1}/D_i+e_{i+1}/D_{i+3}).
\end{equation}
Here \(1+p_i\) is the reference \emph{enclosing} quadrilateral area at tip \(i\): its three retained side lines and the line through the deleted vertex parallel to the new diagonal. The deleted-tip \emph{inscribed} quadrilateral instead has area \(1-e_i\). These formulae and the cap price construction are from \cite[Sec.~2.4 and Sec.~3]{Heddon}; all index arithmetic is modulo five.

We use the exact certificate files of Heddon's v1.1.0 release \cite{Repo}. The three lower-band computations use dyadic boxes, with exclusion by checked geometric contractors, improvement of the maximal inscribed pentagon, or a weighted mean of admissible enclosing-quad areas. The upper-band computation uses a finite certificate of moment inequalities in three sampled edge normals. A separate wall certificate controls central-section trapezoids. These are inherited mathematical reductions and exact witnesses, rather than empirical tests. We check explicitly the stronger threshold hypotheses needed here.

Put \(U=2^{36}\), \(R=\lfloor rU\rfloor\) and \(v=\lfloor\sqrt5U\rfloor\), and set
\[
 \rho=R/U,\quad b=(v+1)/U,\quad
 c=\max\{\rho,3/b\}=\frac{206158430208}{153661421360}<r.
\]
The inequalities \(\rho<r\), \(c<r\), \(c>1.3415\) follow by exact integer comparisons. For either minimum \(q_*=q(P)\) or \(q_*=\qc(P)\), suppose \(q_*>cH\).

\begin{lemma}[Lower-contractor transfer]\label{lem:contract}
All geometric cuts in the lower readers of \cite{Repo} are valid under \(q_*>cH\), with their existing outward-rounded constants. In particular for every vertex triangle of area \(A\), \(A/H<(b-1)/2\).
\end{lemma}
\begin{proof}
Every chord enclosure has area at least \(q_*\). For any inscribed vertex quadrilateral of area \(B\), translate its four side lines to support the polygon. The mixed-area estimate of \cite[Sec.~3.2]{Heddon} gives area at most \((B+\sum_j z_j)^2/B\le H^2/B\), where \(z_j\) are the largest exterior triangles along its sides: the cap interiors are disjoint. Hence \(B<H/c\le H/\rho\). The diagonally parallel enclosing parallelogram of a maximum quadrilateral has area \(2M\); thus \(M>cH/2\). The exact squared defect in the translated-quad identity is unchanged, so the secant pressure bounds using \(\rho\) remain valid.

The one cutoff that uses an upper dyadic approximation to \(\sqrt5\) needs a separate calculation. For an inscribed vertex triangle, let its cap areas be \(d_i\), its peak exterior triangle areas \(z_i\), and \(Z=\sum z_i\). Inserting the peak on side \(i\) and using the translated-area estimate for the resulting quadrilateral gives
\[
 A+Z+d_i-z_i>\sqrt{cH(A+z_i)}\ge c(A+z_i).
\]
For a zero peak use the triangle itself, allowing a repeated point. The last step uses \(A+z_i\le M<H/c\). Summing yields \((3c-2)A<H+(2-c)Z\). Since \(Z\le3(M-A)\), it follows that \(4A<H+3(2-c)M\), and hence
\[
 A/H<(3/c-1)/2\le (b-1)/2.
\]
Also \(A+z_i+z_j\le F\) for distinct \(i,j\), yielding \((3c+2)A<2H+3(2-c)F\); the reader's weaker bound with \(\rho\) follows by using \(q_*>\rho H\) throughout. The remaining target-dependent ear, cap, and pressure cuts use \(\rho\) in \texttt{base/domain.hpp}, \texttt{base/trim.hpp}, and \texttt{inc/intervals.hpp}. For example maximality of \(T\) bounds each exterior triangle of a vertex quadrilateral by \(1-B\), giving \(\rho HB<(4-3B)^2\). Applying the translated bound at \(B=1-e_i\) gives the root ear cuts; the defect-refined radical bounds retain the same lower rational target. Pivot ceilings, cap-area identities, maximality swaps, and the other geometric constraints are independent of the target. The cone and trapezoid support prices also use only the weaker threshold \(\rho\). Thus the necessary domains checked in the three released lower readers are valid under the stated failure assumption.
\end{proof}
\begin{proposition}\label{prop:middle}
For \(1/25\le S\le43/200\), \(q_*/H\le c\).
\end{proposition}
\begin{proof}
The certificates \texttt{Min200.mix} and \texttt{closed215.mix} in \cite[Sec.~3.5]{Heddon} exhaust their necessary domains. By Lemma~\ref{lem:contract}, every hypothetical failure belongs to one of the certified boxes. Empty leaves use geometric contradictions, swap leaves contradict maximality of \(T\), and priced leaves bound a nonnegative weighted mean of chord-admissible enclosure areas strictly below \(\rho H\). At least one enclosure is below that bound, contradicting failure. The closed intervals include the joining endpoint. See Section~\ref{sec:replay} for the unchanged exact replays.
\end{proof}

\section{The small-surplus band}
The exact lower reader for \texttt{zero40.txt} uses W (fixed-weight) leaves and I (shape-dependent-weight) leaves. At a W leaf the reader checks a strict bound for the weighted reference surplus and cap costs below \((\rho-1)\) times the positive weight sum; thus \(q_*<\rho H\). At I leaves the weights are
\[
 L_i=D_iD_{i+3}/e_i>0 .
\]
This weighting and reference slack estimation already occur in the upstream lower reader (in particular \texttt{inc/weight.hpp}); we give a transparent independent ear-area derivation for the precise bound required here. The I-leaf conclusion is
\begin{equation}\label{eq:ileaf}
 q_*\le 1+ \frac{\sum_i L_i p_i}{\sum_i L_i}+\rho S.
\end{equation}

We recall the inherited geometric price interface and explain why it applies to the chord minimum. Each nonzero concave, piecewise-linear cap over side \(i\) can be represented as a positive mixture of pure tents of common area \(s_i\), where \(s_i\) is the normalized cap area and \(\sum s_i=S\). In the cap chart on \([0,1]\) with doubled area units, the mass of the normalized tent with peak \(u\) is \(u(1-u)(-y''(\{u\}))/s_i\); integration of the Green function gives total mass one. A zero cap has zero cost. At a switch point take a consistent one-sided derivative of the actual cap and every atom. The source uses right derivatives at rising switches and left derivatives at falling switches (consistently in each reflected chart); these give means of the corresponding atom intercept-slope pairs. Equivalently, left derivatives at every switch can be used since the seam tests bound both possible limits. At a cap vertex the actual chosen support is parallel to an incident side of the polygon. A flat support is parallel to a side of \(T\), the external pivot to a diagonal of \(T\), and the divider lines are only used to estimate area. Hence the enclosures have chord directions.

The strip-area estimates in \cite[\texttt{geometry.md}, \texttt{shifted.md}]{Repo} give convex costs in intercept and slope, via the nonnegative-slant quadratic perspective \(g x^2/(1+gm)\) with positive denominator. In the zero-shift case the rising per-area cost, in the scaled parameters of the reader, is bounded by the positive part of
\((u-V)^{-1}-\sigma^2(u+G)^{-1}\), the falling cost by \((1+\sigma)^2/(1-u-G)\), and a flat alternative by \(2(1+\sigma)+G+V\). On each applicable branch the denominators are positive; the positive part of the rising function is decreasing and convex (differentiate where it is positive), and the falling function is increasing and convex. For the weighted sum over the three cap roles, the common switch knots partition the interval into convex pieces. Outside the extreme knots the applicable costs are monotone toward the nearest knot (including reflected roles). Thus evaluating three knots suffices, not just sampling arbitrarily chosen tent peaks. The reader checks both limits at seams and the divider constraints exactly.

For completeness, the ordering of the supports used in the inherited construction persists for the one-sided choices above. In an external-leg chart the pivot has equation \(t=-\sigma-g_{\rm ext}y\), with \(g_{\rm ext}=(1+\sigma)/e-c_{\rm sh}\), and transversality follows from the checked positive factor \(1+g_{\rm ext}m\) for the cap line of slope \(m\). At an internal joint with positive strip denominators \(D,E\) and divider shares \(a,b\), the transverse factor is
\[
 \frac{1-c_{\rm sh}m}{aD}+\frac{1-f_{\rm sh}n}{bE}.
\]
The pivot slope ceilings make both terms nonnegative. If both vanish, the two incident cap pieces would have extremal slopes, lying on the same pivot in opposite directions at a supposed extreme vertex, impossible. Thus all turns remain positive through the deformation from the reference enclosure. This is the local strip-joint identity of \cite[\texttt{shifted.md}]{Repo}. The four actual supporting half-planes bound a containing quadrilateral with permitted directions. The price multipliers and geometric cap decomposition therefore apply to \(q_*\) in either sense. In particular the rational tests in \texttt{Audit::identity} bound the weighted charge on each cap by \(\rho s_i\sum L_i\). Summing these charges over the common mixture gives \eqref{eq:ileaf}.

\begin{lemma}[Weighted reference bound]\label{lem:ear}
For \(e_i\) satisfying \eqref{eq:gauss} and \(0.2245\le e_i\le0.46\),
\[
 \sum_i L_i p_i\le(r-1)\sum_iL_i.
\]
Equality implies \(e_i=(5-\sqrt5)/10\) for all \(i\).
\end{lemma}
\begin{proof}
Multiplying and summing cyclically gives \(\sum L_ip_i=4-2\sum e_i\). Set
\[
\begin{gathered}
 e^*=(5-\sqrt5)/10,\qquad d=1-2e^*=1/\sqrt5,\qquad
 \phi=(1+\sqrt5)/2,\\
 x_i=e_i-e^*,\qquad X=\sum x_i,\qquad
 \Delta=\sum_i(x_i-x_{i+1})^2.
\end{gathered}
\]
Then \(d/e^*=\phi\), and the pentagon relation becomes \(dX=\sum x_ix_{i+1}\).
 An exact expansion gives
\[
 L_i=\frac{d^2}{e^*}-(\phi^2+2\phi)x_i-\phi(x_{i+2}+x_{i+3})
       +\frac{(\phi^2x_i+x_{i+2})(\phi^2x_i+x_{i+3})}{e_i}.
\]
Denote the last fraction by \(R_i\). Since \(2/(r-1)-\phi^2-4\phi=-2\phi\), the difference in the claimed inequality divided by \(r-1\) is \(\sum R_i-2\phi X\). Split the numerator of \(R_i\) into half the two squares minus half their squared difference. The sum of the positive terms is \(\phi^2(\Delta+X^2)\), by \(\phi^4+1=3\phi^2\); the sum of the subtracted terms is \(\Delta/2\). Writing \(m_e=\min e_i\), \(M_e=\max e_i\), gives
\[
 \sum R_i\ge
 \left(\frac{\phi^2}{M_e}-\frac1{2m_e}\right)\Delta+
 \frac{\phi^2}{M_e}X^2.
\]
The five-cycle Fourier decomposition gives
\[
 \sum_i x_ix_{i+1}\le X^2/5+(\sqrt5/10)\Delta.
\]
Indeed on the constant mode the contribution is \(X^2/5\); on nonconstant modes the largest ratio of the adjacent-product form to difference energy is \(\cos(2\pi/5)/(2-2\cos(2\pi/5))=\sqrt5/10\).
 Using \(dX=\sum x_ix_{i+1}\), we conclude
\[
 \sum R_i-2\phi X\ge
 \left(\frac{\phi^2}{M_e}-\frac1{2m_e}-\phi\right)\Delta+
 \left(\frac{\phi^2}{M_e}-\frac{2\phi}{5d}\right)X^2.
\]
Both coefficients are positive with \(m_e\ge449/2000\), \(M_e\le23/50\), as verified using \(2.236<\sqrt5<2.237\). Equality thus requires \(\Delta=X=0\).
\end{proof}
\begin{proposition}\label{prop:small}
For \(0\le S\le1/25\) we have
\[
 q_*/H\le \max\{c,(r+\rho S)/(1+S)\}.
\]
\end{proposition}
\begin{proof}
If \(q_*\le cH\), this is immediate. Otherwise \(1-e_i<H/c\), giving \(e_i>1-1.04/c>0.2245\). Lowering four ears to their common minimum \(m\) in \eqref{eq:gauss}, whose partial derivatives are positive and remain so upon decreasing coordinates, gives
\[
 e_i\le(1-4m+3m^2)/(1-2m)<0.46.
\]
Here \(m<1/2\) and the rational function decreases on the relevant interval, so substitution at \(m=449/2000\) suffices. The small-band tree under Lemma~\ref{lem:contract} selects a W or I leaf or a contradictory empty box. W contradicts failure; at I, \eqref{eq:ileaf} and Lemma~\ref{lem:ear} give \(q_*\le r+\rho S\). Divide by \(H=1+S\).
\end{proof}

\section{The upper band and relaxed wall}
Write \(C=10537222/10^7<r\pi/4\), \(\Gamma=10029/10000\), and normalize temporarily to perimeter \(2\pi\) after a minimum-perimeter area-preserving affine transformation, as in \cite[Sec.~4.1]{Heddon}. Let \(\mathsf t=H/\pi\). For a unit normal \(u\), let \(a(u)\) be the half-width and \(s(u)\) the half-length of the section at the middle level between its two supporting lines. The enclosing central-section trapezoid has area \(T(u)=4a(u)s(u)\).

\begin{lemma}[Relaxed chord wall]\label{lem:wall}
Let \(\alpha=1/9+10^{-8}\) and
\[
c'=\frac{2}{1+\alpha}=\frac{1800000000}{1000000009}<\frac95.
\] If \(\qc\ge c'M\), then \(\qc\le\Gamma T(u)\) in every direction \(u\).
\end{lemma}
\begin{proof}
We use the wall reduction in \cite[\texttt{square\_reduction.md}, \texttt{bracket.md}, \texttt{reduced\_wall.md}]{Repo}. Start with a genuinely strict wall violation \(\qc>\Gamma T(u)\). This gives, in the source square coordinates, \(m=\qc/2>\Gamma D/h\), where the source notations are \(p=1-s\), \(v=1-t\), \(X=s+pb\), \(Y=1-vb\), \(D=v+tp\), \(U=vX^2=hc\), and \(V=pY^2=hd\), with \(h>0\). The axial tests give \(m\le c/s+d\) and \(tm\le tc+d\); the scale bounds \(h\le U/p,V/v\) are unchanged. We examine the only two restrictions depending on the separate ratio hypothesis \(\qc/M>9/5\). The lower vertical middle-section endpoint \((0,-j)\) gives \(m\le c+j\), and the first crossing diagonal determinant yields \(M\ge c+j+pu\) (now \(u\) denotes the source scalar crossing parameter). Our hypothesis implies \(M\le(1+\alpha)m\); therefore \(pu\le\alpha m\). In the second crossing for slope increment \(\lambda\ge0\), the source deviation estimate yields \(M\ge c+j+(p+\lambda)u\), hence \((p+\lambda)u\le\alpha m\). For \(\lambda<0\) the latter inequality follows from the first. This replaces the old two bounds at \(\alpha=1/9\) by their weak relaxed forms. The nonvertex test still uses \(p>s\alpha\), so \(\xi=u/m\le\alpha/p<1/s\) there. All remaining strict conditions derive from the separate strict wall violation, not from a strict ratio bound. Thus the seven closed-box polynomial exclusion rules are valid at the relaxed \(\alpha\), provided their rational Bernstein signs are checked at that value.

The original \texttt{optwall.tree} was replayed with the parameter changed explicitly from \(1/9\) to \(1/9+10^{-8}\) in \texttt{bernaudit.cpp}; every required weak order comparison and strict exclusion passed, with zero open leaves, as recorded in Section~\ref{sec:replay}. This is a new exact check at the weakened parameter, not an assumption of numerical slack. It excludes the strict violation and proves the wall conclusion.
\end{proof}

\begin{proposition}\label{prop:upper}
If \(S\ge43/200\), then \(q(P)/H\le4C/\pi<r\) and
\[
 \qc(P)/H\le\gamma:=\max\{4C/\pi,\sqrt{c'}\}<r.
\]
\end{proposition}
\begin{proof}
We use the angular-row proof of \cite[Sec.~4]{Heddon} and the witness \texttt{whole215.cert}. Its normal measure is the probability distribution on edge normals with masses proportional to edge lengths; its first and second circular moments vanish. The necessary input comparisons for the failure-dependent rows are
\[
 a(u)a(u+z)\ge C\mathsf t|\sin z|,\quad
 a(u)s(u)\ge (C/\Gamma)\mathsf t\quad\text{for arbitrary }u,
\]
and \(a(u)s(u)\ge C\mathsf t\) at actual chord normals, as well as the lower area \(q>4Ca_0\) for the two-chord support-cone rows, where \(a_0\) is the lower endpoint for \(\mathsf t\) in a given slab. These are the support assumptions used by \cite[Sec.~4.7, Table~2]{Heddon} and \cite[\texttt{three\_edges.md}, \texttt{cones.md}, \texttt{products.md}]{Repo}. All other inputs are geometric identities, moments, and the fan deficit \(1-F/H\ge43/243\).

In the unrestricted case, assume \(q>4CH/\pi\). The two strips enclose a parallelogram of area \(4a(u)a(u+z)/|\sin z|\). The middle-section trapezoid has area \(4a(u)s(u)\) and encloses the polygon in every direction. These yield the strip product and the stronger arbitrary-direction trapezoid bound \(a(u)s(u)>C\mathsf t\), bypassing the wall entirely. The two-cone enclosure comparisons likewise follow from \(q>4C\mathsf t\ge4Ca_0\).

In the chord case assume \(\qc>\gamma H\). The translated-quad comparison gives \(\qc M\le H^2\), so \(\qc/M\ge(\qc/H)^2>c'\). The relaxed wall supplies \(a(u)s(u)\ge \qc/(4\Gamma)>C\mathsf t/\Gamma\) in every direction; at marked chord directions the direct trapezoid gives \(>C\mathsf t\). The strip comparison follows by the source reduction of arbitrary strip directions to marked directions with no greater area. The cone lower bound follows from \(\qc>4C\mathsf t\ge4Ca_0\). Thus in either case every failure-dependent hypothesis is established.

For both minima, the right-angle arithmetic--geometric mean applied to the strip inequality gives \(C\mathsf t\le1\), hence \(D=1-\mathsf t>1/20\). The finite support representation gives \(\mathsf t=\E[(\pi-Y)\sin Y]\), where \(Y\) is the edge-normal difference modulo \(2\pi\). Since \((\pi-Y)\sin Y\ge\sin^2Y\), the vanishing second moment gives \(D\le1/2\). Thus the closed slab interval is covered. In Heddon's finite angular computation, the conditional support, harmonic, energy, fan, cone and joint inequalities have nonpositive expectations under the verified geometric inputs; the exact certificate supplies a strictly positive weighted combination over every small closed triangle of the circular-gap simplex in every slab, after symmetrizing over the six labelings and reflection. Its expectation would be strictly positive, a contradiction. We import those row formulae and their geometric implications from \cite[Sec.~4]{Heddon} and \cite[\texttt{elementary.md}, \texttt{three\_edges.md}]{Repo}, and use the unchanged exact witness (replay in Section~\ref{sec:replay}).
\end{proof}

\section{Rigidity and stability}
Propositions~\ref{prop:middle}, \ref{prop:small}, and \ref{prop:upper} give the polygonal part of Theorem~\ref{thm:sur}, for example with deficit
\[
 \min\{r-c,(r-\rho)\min(\eps,1/25)/(1+\min(\eps,1/25)),r-\gamma\}>0.
\]
The bound also applies to unrestricted minima of polygons. For a body \(K\) fix a maximum-area pentagon and choose increasing inner polygons \(P_n\) containing it with \(P_n\to K\) in Hausdorff distance. Then \(F(P_n)=F(K)\) and \(S(P_n)\to S(K)\) by continuity of area. For \(K_n\to K\) with nonempty interior, let \(o+aB\subset K\), \(h_n=d_{\rm H}(K_n,K)<a\). Support-function comparison gives
\begin{equation}\label{eq:sandwich}
 o+(1-h_n/a)(K-o)\subset K_n\subset o+(1+h_n/a)(K-o).
\end{equation}
Monotonicity and area scaling give continuity of \(q\) on this class. If \(S(K)\ge\eps>0\), use the polygon bound at \(\eps/2\) for large \(n\) and pass to the limit. This proves Theorem~\ref{thm:sur}. If equality occurs then \(S=0\), and a maximum pentagon contained in the body has equal area; a proper inclusion of full-dimensional compact convex bodies would strictly increase area. Thus the body is a pentagon. A triangle or quadrilateral has ratio 1, and the pentagon equality theorem \cite{Hong} gives precisely the affine-regular pentagons. Both minima equal \(r|P|\) there by the known pentagon result. Theorem~\ref{thm:rig} follows, with no need to pass the chord minimum to arbitrary convex bodies.

We next prove global stability. John's ellipsoid theorem \cite{John} puts every body in normalized form \(B\subset K\subset2B\), a compact class in Hausdorff distance by Blaschke selection. A regular pentagon inscribed in the unit disk gives the uniform bound \(\tau(K)\le T_0=2\sec(\pi/5)-1\). Fix a positive \(\eps_0<T_0\) within Schubr's local stability range. His Theorem~1.1 \cite{Schubr} supplies a positive local lower constant for polygons. For the classical all-body version, one can pass this local estimate from polygons using his normalized Hausdorff distance \(d\): exhaust a normalized body by polygons containing its fixed maximal-area triangle, so their affine normalization is shared. Distance to the normalized affine-regular class is 1-Lipschitz in the Hausdorff metric. Decrease \(\eps_0\) beforehand so that the local comparison of \(d\) with \(\tau\) in \cite[Lemma~3.2]{Schubr} forces \(d(K)\) and, for large \(n\), \(d(P_n)\) sufficiently small to ensure \(\tau(P_n)\) lies in Schubr's local polygonal range. His polygonal lower estimate in \(d\), continuity of unrestricted \(q\), area, and \(q\le\qc\) then transmit the estimate to the body; the same comparison gives the lower estimate in \(\tau(K)\). This argument uses continuity of \(d\), not an inference that comparability alone implies continuity of \(\tau\). The upper estimate for either minimum is already Schubr's global Lemma~3.2: \(L\subset K\subset o+\lambda(L-o)\) gives \(q(K)\ge r|L|\) and \(|K|\le\lambda^2|L|\), hence deficit \(\le r(1-\lambda^{-2})\le2r(\lambda-1)\). Take the infimum over admissible triples.

For classical \(q\), compactness implies that the deficit has positive infimum on \(\tau\ge\eps_0\). Otherwise a normalized sequence with vanishing deficit converges along a subsequence to an equality body \(K_*\) by continuity. Theorem~\ref{thm:rig} makes it affine-regular; \eqref{eq:sandwich} then gives \(\tau(K_n)\le2h_n/(a-h_n)\to0\), contradiction. Taking that positive infimum divided by \(T_0\) and the smaller of it and the local constant establishes the unrestricted lower estimate.

For chord minima we do not presume continuity at arbitrary limits. Suppose normalized finite polygons satisfy \(\tau(P_n)\ge\eps_0\) and \(\qc(P_n)/|P_n|\to r\). Eventually each has at least five vertices; by Theorem~\ref{thm:sur} its surplus tends to zero. Extract a subsequence \(P_n\to K_*\) and convergent tuples of the five vertices of maximal inscribed pentagons \(T_n\). Their limiting hull \(T_*\subset K_*\) has equal area since \(S(P_n)\to0\). Hence \(K_*=T_*\) is a polygon of at most five extreme vertices.

We need only upper semicontinuity at this special polygonal limit, a phenomenon already noted by Schubr \cite[proof of Corollary~1.2]{Schubr}. Let \(W\) be an optimal chord enclosure of \(K_*\) with supports translated inward to the actual support offsets. Every normal of \(W\) is orthogonal to a difference of distinct extreme vertices of \(K_*\), hence of distinct limits of the \(T_n\) vertices. Approximate these normals by oriented unit chord normals of the matching pairs in \(T_n\). Their positive-spanning property persists: boundedness of \(W\) implies that the maximum dot product of its outward normals with a unit direction has a strictly positive minimum over the unit circle. Take the true supporting half-planes of \(P_n\) with the approximating normals; their intersection \(W_n\) is a chord-admissible enclosure. The offsets converge and the positive-spanning bound gives uniform boundedness. Every limit point of points in \(W_n\) lies in \(W\); hence eventually \(W_n\) lies in any prescribed exterior neighbourhood of \(W\). Consequently
\[
 \limsup \qc(P_n)\le \limsup|W_n|\le |W|=\qc(K_*).
\]
Together with area and ratio convergence this forces \(\qc(K_*)=r|K_*|\); the limit is necessarily affine-regular by Theorem~\ref{thm:rig}. Then \eqref{eq:sandwich} gives \(\tau(P_n)\to0\), contradiction. Thus the far-region chord deficit has positive infimum, independent of vertex count. Combine its quotient by \(T_0\) with Schubr's local lower constant. The smaller of the two resulting lower constants works for both statements in Theorem~\ref{thm:stab}. No claim is made concerning general chord continuity or a chord ratio for arbitrary convex bodies.

\section{Exact replay and dependencies}\label{sec:replay}
The computations use Heddon's pinned v1.1.0 release \cite{Repo}, archive of length 31,533,072 bytes, named \par\noindent\path{VighChord-GMP-Certificates-and-Readers-v1.1.0.zip}.\par SHA-256:
\begin{quote}\small\ttfamily 48a3f782b3edd152c058d8a7e863311fc204707fbb4e593580d6d3d3c9141d21\end{quote}
All five witness digests matched the upstream Table~8. Subsequent GNU C++20/GMP replays used exact rational/integer checking, with signed-overflow traps and no fast math for the lower readers. The two middle traversals took approximately 2762 and 5480 seconds with four threads on the Linux replay machine. Every run exited zero and exhausted its domain. Summary:
\begin{center}
\small
\begin{tabular}{@{}lll r@{}}
\toprule
File & Nodes or slabs & Main checks & Open\\
\midrule
\texttt{zero40.txt}&1551&719 W, 38 I leaves&0\\
\texttt{Min200.mix}&345331&170625 priced leaves&0\\
\texttt{closed215.mix}&1184833&588155 priced leaves&0\\
\texttt{whole215.cert}&82&529230 coefficients&0\\
\texttt{optwall.tree} (original)&323&364 polynomial signs&0\\
\texttt{optwall.tree} (relaxed)&323&364 polynomial signs&0\\
\bottomrule
\end{tabular}
\end{center}
The middle witnesses cover 3259 and 3198 roots. Their empty and swap leaves number respectively 1872,169 and 2935,1327. The small witness has 19 empty leaves. Each wall run has 162 leaves, depth 31, and 23,985 exact Bernstein coefficients. The upper replay checks 15,355 weights and reports a positive exact scaled margin floor of \(3657083785/10^{18}\).

The only change in the relaxed wall computation is replacing the parameter literal \verb|a(Q(1,9))| by \verb|a(Q(1,9)+Q(1,100000000))| in \texttt{bernaudit.cpp} and updating its printed parameter label. The witness itself is byte-identical to the original. The modified reader reconstructs the polynomial signs using the altered parameter and reruns all comparisons. The companion reproducibility script (anc/replay.py) verifies the pinned archive and witness hashes, algebraic identities and threshold inequalities, and optionally replays all five files plus the relaxed wall check. No new witness search or sampling is involved.

\paragraph{Proof dependencies.} We explicitly rely on the geometric lower pricing lemmas and angular-row formulae of \cite{Heddon} and their computational interpretation in \cite{Repo}. The numerical acceptance of the finite witnesses is separate from the mathematical interpretation of the readers. The principal new tasks were the lowered-threshold transfer, use of the weighted-reference bound to preserve a strict surplus coefficient, weakening and then relaxing the chord wall, and the limiting arguments proving rigidity and global stability. The existing Lean verification concerns Heddon's inequalities only, not the new equality or stability assertions of this paper. Separately, a separately retained partial Lean module (not included in the Hexagon deposit) checks eight algebraic supporting lemmas, including the five-cycle spectral bound, rational thresholds, weighted-reference expansion, summed remainder estimate, and nonnegative deficit. All eight check in Lean 4.37.1 against the same pinned Mathlib revision with only the standard axioms. This does not verify the entire weighted-reference lemma, the changed geometric interfaces, certificate soundness, rigidity, or stability. The public notes cite intermediate expositions (notably \texttt{refs/proof.md} and \texttt{refs/proof\_affine.md}) not located as standalone files in the pinned release. This limits the documentation of the inherited geometry; successful finite replays do not by themselves resolve that limitation.

\paragraph{AI assistance.} OpenAI ChatGPT agents were used extensively to search the literature, develop the mathematical arguments, write and run verification code, conduct internal adversarial checks, and draft this manuscript. These agent-led checks are not independent human review.

\end{document}